\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={Beyond the orthoplex in angular nearest neighbor search}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathcal C}
\newcommand{\Q}{\overline\Phi}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\argmax}{arg\,max}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Beyond the orthoplex in angular\\[2pt]
nearest neighbor search\par}
\vspace{7pt}
{\small Research manuscript \quad $\cdot$ \quad 27 December 2026}
\end{center}
\begin{abstract}
We prove Laarhoven's conjecture on the suboptimality of the orthoplex
for Gaussian project-and-partition hashing. For any fixed $a>1$, a
single cyclic code of $\lceil k^a\rceil$ sites in dimension $k$ beats
the orthoplex simultaneously at every acute angle once $k$ is large
enough. At each fixed angle it removes a fraction $1-1/a+o(1)$ of
the excess over the limiting exponent $\beta=\tan^2(\theta/2)$.
A second construction uses regular hexagons in orthogonal planes.
It gives a strict fixed-angle improvement with linear decoding time.
We also optimize over all finite measurable partitions of the
projected sphere. The minimum possible excess, interpreted as an
infimum, is
$(1-\beta)\sqrt{\beta(\log k+\log\log k+O_\theta(1))/k}$.
We determine the necessary effective number of cells. Random
Voronoi partitions of the predicted size attain the bound with
high probability. The proofs use Gaussian maxima for the
uniform comparison and a two-point spherical cap estimate for the
dimension bound.
\end{abstract}

\section{The question}

A common rule for angular retrieval is to project a vector onto $k$
Gaussian coordinates and return the index and sign of the largest
coordinate in absolute value. This is the nearest-site rule for the
orthoplex $\OO_k=\{\pm e_i:1\le i\le k\}$.
Is there a better partition of the same projected space?
Laarhoven \cite[Conjecture~5]{Laarhoven} asked whether, for each
acute angle, the orthoplex is beaten in every sufficiently large
dimension. We answer this question and determine the first two
orders of the correction to the limiting exponent.

Let $X,Z$ be independent standard Gaussian vectors in $\R^k$ and let
\[
  Y=rX+\sqrt{1-r^2}\,Z,\qquad
  r=\cos\theta\in(0,1),\qquad \beta=\frac{1-r}{1+r}.
\]
This is the joint law of the projections of two unit vectors at
angle $\theta$ by the same matrix of independent standard normal
entries. A finite measurable partition $\PP$ of $S^{k-1}$ labels
each nonzero vector by its direction. With $p_i$ the normalized
surface masses of its cells, write
\[
 S_\PP(r)=\Pr\{\PP(X)=\PP(Y)\},\qquad
 P_\PP=S_\PP(0)=\sum_i p_i^2,\qquad
 \rho_\PP(r)=\frac{\log(1/S_\PP(r))}{\log(1/P_\PP)}.
\]
We use natural logarithms, take $P_\PP<1$, and use independent
projected directions as the far baseline. For a finite set $\CC$
of distinct unit sites we use the same subscripts for its partition
by $\argmax_{c\in\CC}\ang{c}{X}$. Ties have probability zero.
Put $\Delta_\PP(r)=\rho_\PP(r)-\beta$.

\begin{theorem}[Uniform improvement]\label{th:uniform}
Fix $a>1$. For each sufficiently large $k$ there is a cyclically
transitive code $\CC_k\subset S^{k-1}$ of $\lceil k^a\rceil$ sites
such that
\begin{equation}\label{eq:uniform}
 \limsup_{k\to\infty}\ \sup_{0<r<1}
 \frac{\Delta_{\CC_k}(r)}{\Delta_{\OO_k}(r)}<1 .
\end{equation}
For each fixed $0<r<1$, the ratio tends to $1/a$. In particular the
same code beats the orthoplex for all $0<\theta<\pi/2$.
\end{theorem}

\begin{theorem}[Optimal dimension dependence]\label{th:sharp}
For fixed $0<r<1$, let $R_k$ be the infimum of $\rho_\PP(r)$ over
all finite measurable partitions of $S^{k-1}$, or over just the
partitions induced by finite spherical codes. In either case,
\begin{equation}\label{eq:dim}
 R_k=\beta+(1-\beta)\sqrt{\frac{\beta}{k}
             \big(\log k+\log\log k+O_r(1)\big)} .
\end{equation}
Every sequence with $\Delta_\PP(r)\sim
(1-\beta)\sqrt{\beta\log k/k}$ must have
\begin{equation}\label{eq:size}
 \log(1/P_\PP)\sim T_*=\tfrac12\sqrt{k\log k/\beta}.
\end{equation}
A code of $\lceil e^{T_*}\rceil$ independent uniform sites attains
\eqref{eq:dim} to the indicated precision with probability tending
to one.
\end{theorem}

Since $1/P_\PP$ is at most the number of cells, the last result
also gives the least possible growth of the number of sites on the
logarithmic scale. The two theorems use different budgets.
For instance, $k^2$ sites halve the fixed-angle excess of the
orthoplex to first order. Attaining the optimum in
Theorem~\ref{th:sharp} requires superpolynomially many sites.
Both results concern collision exponents at a given projection
dimension. Evaluation time per projection must be accounted for
separately in an implementation.

There is also a linear-time answer to the original fixed-angle
question. Pair the coordinates and use the six vertices of a
regular hexagon in each pair of coordinate axes. Return the single
highest score over all pairs. Thus the sites form a union of
hexagons in orthogonal planes. Ignore the last coordinate if $k$
is odd. Call this code $\mathcal H_k$.

\begin{theorem}[Linear decoding]\label{th:linear}
The code $\mathcal H_k$ has $6\lfloor k/2\rfloor$ sites, takes
$O(k)$ operations to decode after projection, and satisfies,
for every fixed $0<r<1$,
\begin{equation}\label{eq:hex}
 \rho_{\OO_k}(r)-\rho_{\mathcal H_k}(r)
 \sim\frac{1-\beta}{2}\log(3/2)\,
             \frac{\log\log k}{(\log k)^2}.
\end{equation}
\end{theorem}

Section~\ref{sec:blocks} proves this directly. It provides a short
route to the original conjecture independent of the two stronger
asymptotic comparisons above.

\paragraph{Background.}
Andoni et al.\ \cite{Andoni} computed the leading exponent of
cross-polytope hashing and studied lower bounds for restricted
ranges. Laarhoven \cite[Theorem~4 and Section~1.4]{Laarhoven}
proposed comparing cells to caps, optimized the cap expression
numerically in low dimensions, and suggested studying random
codes of superlinear size. Our cap analysis keeps the polynomial prefactors in the
two-point probability. These prefactors determine both the
scale of the optimum and the $\log\log k$ term in \eqref{eq:dim}.
We compare at the actual value of $\sum_i p_i^2$, which allows
arbitrary unequal cells. For the uniform statement we also need
the probability that two nearly identical Gaussian score vectors
have the same maximizing index. We derive the relevant special
case of extremal concurrence \cite{DRS} directly for the arrays
of scores used here.

A related problem fixes the number of equal Gaussian masses and
allows any dimension. Recent preprints by Zhang and Yang
\cite{ZY} and Lu \cite{Lu} study the failure of simplex optimality
in that setting. Our feasible sets are conical, the dimension is
prescribed, and the number of labels enters both collision
probabilities. Theorem~\ref{th:sharp} allows the masses themselves
to vary.

\section{Gaussian inequalities and the code}

We record three facts about $S=S_\PP$. For standard Gaussian measure
$\gamma$ let $T_t f(x)=\E f(tx+\sqrt{1-t^2}Z)$. By the Hermite
expansion and Gaussian hypercontractivity \cite[Chapter~11]{OD},
\begin{align}
 S(r)&=\sum_{j\ge0}b_jr^j,\quad b_j\ge0,\quad b_0=P_\PP,\quad
                       \sum_jb_j=1,\label{eq:H}\\
 \Pr(X,Y\in A)&=\|T_{\sqrt r}\ind_A\|_2^2
       \le \|\ind_A\|_{1+r}^2=\gamma(A)^{1+\beta} .\label{eq:hc}
\end{align}
Here the cells in Gaussian space are cones, and $b_j$ sums the
squared norms of their degree-$j$ components. Thus $S$ increases
with $r$ and $t\mapsto-\log S(e^{-t})$ is concave by H\"older's
inequality. In \eqref{eq:hc} the inequality is strict for
$0<\gamma(A)<1$. Indeed, replacing the indicator by
$\ind_A+\eps\ind_{A^c}$ increases the squared $L^{1+r}$
norm by $O(\eps^{1+r})$ and the squared $L^2$ norm after smoothing
by $2\eps\Pr(X\in A,Y\notin A)+O(\eps^2)$, with positive linear
coefficient. Consequently
\begin{equation}\label{eq:jensen}
 S(r)<\sum_i p_i^{1+\beta}\le P_\PP^\beta,
\end{equation}
by concavity of $x^\beta$ under weights $p_i$. In particular
$\Delta_\PP(r)>0$.

Write $\phi,\Phi,\Q$ for the standard normal density, distribution
and upper tail, respectively. Let $H_r(u)$ denote the probability
that two standard normals with correlation $r$ both exceed $u$.
Borell's Gaussian noise stability theorem \cite{MN} gives
\begin{equation}\label{eq:borell}
 \Pr(X,Y\in A)\le H_r(\Q^{-1}(\gamma(A))).
\end{equation}

\paragraph{A transitive family.}
Put $m=\lceil k^a\rceil$ and $h=\lfloor k/2\rfloor$. For frequencies
$f_1,\ldots,f_h$ modulo $m$, take the sites
\begin{equation}\label{eq:orbit}
 c_j=h^{-1/2}\big(\cos(2\pi f_\ell j/m),\sin(2\pi f_\ell j/m)
                \big)_{\ell=1}^h,\qquad 0\le j<m ,
\end{equation}
padding by zero if $k$ is odd. Simultaneous plane rotations shift
all the indices by one. For independent uniform frequencies and
any nonzero difference $i-j$, the inner product is an average of
$h$ independent mean-zero cosines. Hoeffding's inequality and a
union bound over differences give a choice with
\begin{equation}\label{eq:weak}
 \max_{i\ne j}|\ang{c_i}{c_j}|\le\delta_k
       =\sqrt{6\log m/h}=o(1/\log m).
\end{equation}
Fix such a choice for each large $k$. The sites are distinct and
all cells have mass $1/m$. The scores can be computed by adding
the complex coordinate pairs to their frequency bins and taking
the real part of a discrete Fourier transform, in
$O(k+m\log m)$ arithmetic operations after projection.

Below $m$ can denote the size of either \eqref{eq:orbit} or $\OO_k$,
the latter with $m=2k$. Both are transitive. All off-diagonal
correlations of the scores $W_i=\ang{c_i}{X}$ are $o(1/\log m)$
in absolute value except for the antipodal pairs in $\OO_k$.
Set
\[
 L=\log m,\qquad m\Q(u)=1,\qquad
 u^2=2L-\log L+O(1).
\]
The last formula follows from Mills' estimate
$\Q(x)\asymp e^{-x^2/2}/(1+x)$ for $x\ge0$ and $u\sim\sqrt{2L}$.
We use $L,u$ with these definitions for any code of size $m$.

\section{Linear decoding by orthogonal blocks}\label{sec:blocks}

The improvement in Theorem~\ref{th:linear} is smaller than the error
in an estimate of the exponent up to $O_r(1/\log k)$. We show that
the constant at that order is universal for repeated fixed blocks.

\begin{lemma}\label{lem:blocks}
Fix a set of $q\ge2$ distinct unit vectors. Form a code by taking
$N$ copies in mutually orthogonal subspaces and put $m=qN$.
For fixed $r\in(0,1)$, as $N\to\infty$,
\begin{equation}\label{eq:block}
 S(r)=m^{-\beta}u^{-2\lambda}
 \frac{\Gamma(1-\lambda)^2}{(2\pi)^\lambda\sqrt{1-r^2}}
       \big(1+O(1/L)\big),\qquad \lambda=\frac{r}{1+r}.
\end{equation}
The implied constant may depend on the block and $r$.
\end{lemma}
\begin{proof}
Let $\alpha<1$ be the maximum of $r$ and the inner products of
distinct sites in a single block. Choose a constant $\tau$ with
$1+\alpha<\tau<2$ and let $b=\sqrt{\tau L}$. For either vector the
chance that the largest score falls below $b$ is at most
$\Phi(b)^N$, by keeping one score per block. This is smaller than
any inverse power of $m$, since $N\Q(b)=m^{1-\tau/2+o(1)}$.
We may therefore integrate only over winning scores $x,y\ge b$.

Fix a candidate site and condition on its two scores $x,y$.
Write $z=m\Q(x)$ and $w=m\Q(y)$. We show that the conditional
probability of winning both times is
\begin{equation}\label{eq:win}
 e^{-z-w}\big(1+O(m^{-\eta})\big)
\end{equation}
uniformly on this domain for some $\eta>0$. In a different block
the probabilities of the $2q$ individual exceedance events
sum to $q(z+w)/m$. Any two corresponding scores have
correlation at most $\alpha$, including scores of the same site
on different queries. By considering their sum, the probability
of both events is at most $\exp(-b^2/(1+\alpha))$, also valid for
antipodes. The first two Bonferroni bounds give the probability
of no such event in that block as
\[
 1-q(z+w)/m+O(m^{-\tau/(1+\alpha)}).
\]
Raise this to the power $N-1$ using independence. Since
$(z+w)/m=O(m^{-\tau/2})$, both the accumulated error and the
quadratic correction in the logarithm are polynomially small.
Within the candidate's block each other site of inner product $d$
has conditional first score $N(dx,1-d^2)$ and similarly for $y$
on the second query. Its first chance of winning is at most
$\Q(b\sqrt{(1-\alpha)/(1+\alpha)})$, with zero chance for an
antipode. A union bound over this fixed block proves \eqref{eq:win}.

Let $\phi_r$ be the bivariate normal density of the two scores.
Changing variables from $x,y$ to $z,w$ and summing over the $m$
candidates gives weight
\[
 \frac{\phi_r(x,y)}{m\phi(x)\phi(y)}
  =\frac{m^{-\beta}}{\sqrt{1-r^2}}\,
    \frac{[B(x)B(y)]^\lambda}{(zw)^\lambda}
    \exp\left(-\frac{r(x-y)^2}{2(1-r^2)}\right),
 \qquad B(x)=e^{x^2/2}\Q(x).
\]
Uniformly for $x,y\ge b$, $|x-u|\le|\log z|/b$ and
$|y-u|\le|\log w|/b$, since $u\ge b$ for large $m$ and the
normal hazard rate $\phi(t)/\Q(t)$ is at least $t$ for $t>0$.
Mills' expansion $B(x)=(2\pi)^{-1/2}x^{-1}(1+O(x^{-2}))$ gives
\[
 [2\pi u^2 B(x)B(y)]^\lambda
       \exp\left(-\frac{r(x-y)^2}{2(1-r^2)}\right)
  =1+O\left(\frac{1+|\log z|^2+|\log w|^2}{L}\right).
\]
Indeed $x/u,y/u$ are bounded below by a positive constant, so
their powers with exponent $-\lambda$ are bounded and Lipschitz
there. For the exponential use $1-e^{-t}\le t$.

Multiplying by \eqref{eq:win}, the remaining integral has weight
$e^{-z-w}(zw)^{-\lambda}$ for $0<z,w\le m\Q(b)$.
The logarithmic error terms are integrable under this weight and
the omitted tails decay faster than any power of $m$. Its integral
over the positive quadrant is $\Gamma(1-\lambda)^2$.
This proves \eqref{eq:block}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:linear}]
For the orthoplex use the two-point block $\{-1,1\}$, and for
$\mathcal H_k$ use the regular hexagon. Both codes are transitive,
so $P=1/m$ and \eqref{eq:block} gives
\[
 \Delta=\frac{(1-\beta)\log u+C_r}{L}+O_r(L^{-2}),
\]
with exactly the same $C_r$ for the two blocks. Their log sizes
differ by $\log(3/2)+O(1/k)$. As a function of $L$, the derivative
of $\log u$ is $\Q(u)/(u\phi(u))=O(1/L)$. Hence the numerators
differ by $O_r(1/L)$ and each is
$\tfrac12(1-\beta)\log L+O_r(1)$. Subtracting gives
\eqref{eq:hex}. Each plane needs only three dot products and
their negatives, followed by a global maximum.
\end{proof}

\section{Angles outside the transition near zero}\label{sec:outside}

In this section and the next, $\Delta$ and $S$ refer to either
the cyclic code \eqref{eq:orbit} or the orthoplex.

We first give the estimate that already settles the stated
fixed-angle conjecture. Near $r=0$ it is important to retain
the factor $1-\beta$ even in the error.

\begin{lemma}\label{lem:smallr}
For both codes, uniformly for $0<r\le1/2$,
\[
 L\Delta=(1-\beta)\big(\tfrac12\log L+O(1)\big).
\]
\end{lemma}
\begin{proof}
Let $B(u)=e^{u^2/2}\Q(u)$. In the density integral for $H_r(u)$,
substitute $x=u+(1+r)v$, $y=u+(1+r)w$, with $v,w\ge0$. The
constant and linear parts of the negative log density, apart
from normalization, give $u^2/(1+r)+u(v+w)$. The quadratic
part is at least $(v^2+w^2)/2$ by its smallest eigenvalue.
Since $\int_0^\infty e^{-uv-v^2/2}\,dv=\sqrt{2\pi}B(u)$,
\eqref{eq:borell} gives
\[
 S(r)\le mH_r(u)
 \le m^{-\beta}\frac{(1+r)^2}{\sqrt{1-r^2}}B(u)^{1-\beta}.
\]
The logarithm of the prefactor before $B(u)^{1-\beta}$, excluding
$m^{-\beta}$, is $O(r)=O(1-\beta)$. Also
$-\log B(u)=\tfrac12\log L+O(1)$. This proves the lower bound
on $\Delta$.

For the other direction, the bilinear form $\E f(X)g(Y)$ is
positive semidefinite by smoothing with $T_{\sqrt r}$. Apply
Cauchy--Schwarz to a cell indicator $\ind_A$ and
$g(x)=\exp(\lambda\ang{c}{x}-\lambda^2/2)$ for its site $c$.
Write $d=\E[\ang{c}{X}\mid X\in A]$. Conditional expectation and
Jensen's inequality give
\[
 \E\ind_A(X)g(Y)\ge m^{-1}\exp(\lambda rd-\lambda^2r^2/2),
 \qquad \E g(X)g(Y)=e^{\lambda^2r}.
\]
Taking $\lambda=d/(1+r)$ yields
\[
 \Pr(X,Y\in A)\ge m^{-2}\exp\big(rd^2/(1+r)\big).
\]
By transitivity $d=\E\max_i W_i$. We claim that $d^2\ge u^2-O(1)$.

Indeed, the pairwise correlations are bounded above by
$\delta=o(1/L)$ with $\delta\ge0$. Comparing to independent
standard normals $G_i$ with a common component added gives
\[
 d\ge\E\max_i\big(\sqrt{1-\delta}\,G_i+\sqrt\delta\,G_0\big)
   =\sqrt{1-\delta}\,\E\max_{1\le i\le m}G_i .
\]
For completeness, interpolate the covariance linearly from that of
$W$ to the comparison covariance. For the smooth maximum
$t^{-1}\log\sum_i e^{t x_i}$, $t>0$, Gaussian integration by parts
gives the derivative of its expectation as half the sum of
covariance increments times expected second derivatives. Diagonal
increments vanish and the mixed derivatives are nonpositive.
One can add independent noise of variance $\eps$ at both ends and
then let $\eps\downarrow0$, followed by $t\to\infty$.

The expected deficit below $u$ of the independent maximum is
$O(1/u)$. For $0\le z\le u^2$, translating the normal integral gives
$\Q(u-z/u)\ge e^{z/2}\Q(u)$, so the probability of a deficit
at least $z/u$ is at most $\exp(-e^{z/2})$. The integral below
zero is bounded by $2^{1-m}\int_0^\infty\Q(x)\,dx$. This proves
the claim since $\delta u^2=o(1)$. Summing over cells now gives
\[
 L\Delta\le(1-\beta)(L-d^2/2)
          \le(1-\beta)(\tfrac12\log L+O(1)).
\]
\end{proof}

\begin{lemma}\label{lem:tail}
For both codes, uniformly for $1/2\le r<1$,
\[
 S(r)\asymp m^{-\beta}\frac{u^\beta}{1+u\sqrt\beta},
 \qquad
 L\Delta=\log(1+u\sqrt\beta)-\beta\log u+O(1).
\]
\end{lemma}
\begin{proof}
For $x\ge1$ we have, with absolute comparison constants,
\begin{equation}\label{eq:twotails}
 H_r(x)\asymp \Q(x)\Q(\sqrt\beta\, x).
\end{equation}
Conditioning on the first normal exceeding $x$ gives the lower
bound. Using the independent standardized sum and difference
gives the identity, with $G$ standard normal,
\[
 H_r(x)=\E\Q\big(\sqrt{1+\beta}\,x+\sqrt\beta\,|G|\big).
\]
The inequality $\Q(x+b)\le\Q(x)e^{-xb-b^2/2}$ for $b\ge0$
bounds this by $\Q(x)e^{-\beta x^2/2}\E e^{-x\sqrt\beta |G|}$,
which gives the upper bound. Hence $S\le mH_r(u)\lesssim
\Q(\sqrt\beta\,u)$ by \eqref{eq:borell}.

For a matching lower bound let $\Q(v)=\eta/m$ with $\eta=1/10$.
For each site $i$ require both its scores to lie in $[v,2v]$.
This has probability at least $H_r(v)-2\Q(2v)=(1-o(1))H_r(v)$,
since $H_r(v)\ge\Q(v)^2$ and $v^2=u^2+O(1)$.
Conditional on these two scores $x,y$, a competitor with
inner product $b$ with site $i$ has marginal laws
$N(bx,1-b^2)$ and $N(by,1-b^2)$. This follows by projecting
off $c_i$ in the two Gaussian vectors. An antipodal competitor
cannot win. For the others $|b|v^2=o(1)$ uniformly, so each
conditional probability of exceeding $v$ is at most
$(1+o(1))\eta/m$ by Mills' ratio. A union bound leaves conditional
probability at least $1-3\eta$ that this site wins twice.
The winning events are disjoint. Thus
\[
 S(r)\gtrsim mH_r(v)\asymp\Q(\sqrt\beta\,u).
\]
Finally $e^{-u^2/2}\asymp u/m$ and another use of Mills' estimate
give the result.
\end{proof}

For fixed $r$, the two lemmas give the same leading term
\begin{equation}\label{eq:fixed}
 \Delta=\frac{1-\beta}{2}\frac{\log L}{L}+O_r(1/L).
\end{equation}
In particular the ratio in \eqref{eq:uniform} tends to $1/a$ at
every fixed $r$. Write $L_0,u_0$ for the parameters of $\OO_k$,
and $L_1,u_1$ for those of $\CC_k$. We have
$L_1/L_0\to a$ and $u_1/u_0\to\sqrt a$. The same ratio limit for
the excesses holds for any sequence $0<r\le1/2$ by
Lemma~\ref{lem:smallr}. It also holds for $r\ge1/2$ whenever
$\beta L_0\to\infty$. Indeed the main expression in
Lemma~\ref{lem:tail} changes by $O_a(1)$ between the two codes
and diverges, since it equals
$(1-\beta)\log(u\sqrt\beta)+\tfrac12\beta\log\beta+o(1)$
in this range and $\beta\le1/3$.

\section{The transition and arbitrarily small angles}

When $\theta$ has order $1/\sqrt{\log k}$ the spacing of the top
scores and their perturbations have the same order. Bounded
multiplicative errors for $S$ no longer suffice.

\begin{lemma}\label{lem:concur}
Let $s=-u^2\log r\to s_0\in(0,\infty)$ as $m\to\infty$.
For either code, $S(r)\to F(s_0)$, where for independent standard
normals $G,G'$,
\[
 F(s)=\E_G\left[\frac{1}
   {\E_{G'}\exp\{\sqrt{2s}\,(G'-G)_+\}}\right].
\]
Also $1-F(s)\sim\sqrt{2s/\pi}$ as $s\downarrow0$.
\end{lemma}
\begin{proof}
Set $V_i=\ang{c_i}{Z}$ independently of the array $(W_i)_i$ and
consider the points
\[
  (x_i,z_i)=\big(u(W_i-u),V_i\big).
\]
On bounded rectangles they converge to a Poisson point process with
intensity $e^{-x}\,dx\,\phi(z)\,dz$. Here are details accounting for
the dependence. For each fixed $\ell$, a tuple of $\ell$ distinct
indices containing no antipodes has score covariance
$I+E$ with entries of $E$ uniformly $o(u^{-2})$. The corresponding
marks form an independent copy. On bounded rectangles, the density
of the tuple relative to independent points is $1+o(1)$ uniformly.
Indeed the determinant tends to one and the error in the quadratic
form is $o(u^{-2})O_\ell(u^2)=o(1)$. A tuple containing antipodes
cannot place both scores in the window, and there are only
$O_\ell(m^{\ell-1})$ such tuples. Since
$m\phi(u+x/u)/u\to e^{-x}$ uniformly on compact sets, mixed
factorial moments of counts in disjoint bounded rectangles tend to
those of independent Poisson variables of the claimed means.
These moments determine the joint law, giving the asserted local
convergence.

The two maximizers are tight in these coordinates. For the first
maximum the same argument with the marks omitted gives the limit
for scores in bounded windows, and the union bound above $B$ gives
$\limsup_m\Pr(\max_i x_i>B)\le e^{-B}$. The probability there is
no point in $[-B,B]$ tends to $\exp(-e^B+e^{-B})$. The mark at
the maximizing index is an independent standard normal. For the
second maximum apply this argument to
\[
 W'_i=rW_i+\sqrt{1-r^2}V_i,\qquad
 V'_i=-\sqrt{1-r^2}W_i+rV_i .
\]
These two arrays have the original joint law. Inverting the
rotation preserves tightness of the rescaled coordinates at this
index since $u^2(1-r)$ and $u\sqrt{1-r^2}$ are bounded.

On compact sets the transformed second score satisfies
\[
 u(W'_i-u)=rx_i-u^2(1-r)+u\sqrt{1-r^2}z_i
       \longrightarrow x_i-s_0+\sqrt{2s_0}\,z_i .
\]
Thus we need the probability that a single Poisson point maximizes
both $x$ and $x-s_0+\sqrt{2s_0}\,z$. Each score has intensity
$e^{-x}\,dx$ in its own coordinate, so both maxima are finite
and unique almost surely. Restriction to increasing compact
rectangles and the tightness just proved justify passage to the
limit for this event.

Given a candidate $(x,z)$, the intensity of points beating it on at
least one score is $e^{-x}A(z)$, where
$A(z)=\E_{G'}\exp(\sqrt{2s_0}(G'-z)_+)$. Integrating the Poisson
void probability against the candidate intensity gives
\[
 \int_{\R}\phi(z)\int_{\R}e^{-x}
          \exp\{-e^{-x}A(z)\}\,dx\,dz
    =\int_{\R}\frac{\phi(z)}{A(z)}\,dz .
\]
This candidate integration is the Poisson first moment formula,
also obtained on finite windows by conditioning on the point count.
For $t=\sqrt{2s}\downarrow0$, differentiate the reciprocal in
expectation at zero. The difference quotients are dominated after
averaging by the integrable variable
$|G'-G|e^{|G'-G|}$ via conditional expectation. We obtain
$(1-F(s))/t\to \E(G'-G)_+=1/\sqrt\pi$.
\end{proof}

Define
\[
 D(s)=-\log F(s)-s/4,\qquad D(0)=0.
\]
For $r=e^{-s/u^2}$ one has $\beta L\to s/4$. Thus $D$ is a
pointwise limit of $-\log S(e^{-s/u^2})-s/4$, concave functions
by \eqref{eq:H}. It is nonnegative by \eqref{eq:jensen} and
$D(s)\sim\sqrt{2s/\pi}$ at zero. A nonnegative concave function
on the entire half-line cannot decrease. Hence $D(s)>0$ for $s>0$.
Moreover $D(s)/s$ is strictly decreasing. Equality at two positive
arguments would force linearity on the whole segment from zero to
the larger argument, contrary to the infinite slope at zero.

For $-u_0^2\log r\to s_0\in(0,\infty)$ we therefore have
\begin{equation}\label{eq:transition}
 \frac{\Delta_{\CC_k}(r)}{\Delta_{\OO_k}(r)}
 \longrightarrow \frac{D(a s_0)}{aD(s_0)}<1.
\end{equation}

\begin{lemma}\label{lem:smallangle}
For either code, along every sequence with $0<\theta u\to0$,
\[
  1-S(\cos\theta)\sim\theta u/\sqrt\pi .
\]
\end{lemma}
\begin{proof}
Let $\sigma_{ij}$ be the integral of the standard $k$-dimensional
Gaussian density over the common facet of the cones for $i$ and $j$,
using $(k-1)$-dimensional area, and zero if absent. Gaussian
integration by parts on each cone gives
\begin{equation}\label{eq:facets}
 \E\max_i W_i=\sum_{i<j}\|c_i-c_j\|\,\sigma_{ij}.
\end{equation}
Indeed, writing $x$ times the density as minus its gradient and
dotting with $c_i$ gives the inward normal contribution. Combining
the two sides gives exactly the distance in \eqref{eq:facets}.
The boundary at infinity vanishes by Gaussian decay.
All distances are at least $\sqrt2-o(1)$ and the exponential
moment bound $\E\max_i W_i\le\inf_{t>0}(L/t+t/2)=\sqrt{2L}$
implies $\sum_{i<j}\sigma_{ij}\le(1+o(1))u/\sqrt2$.

Along $X\cos t+Z\sin t$, $0\le t\le\theta$, the normal component
for each facet crosses zero with probability $\theta/\pi$, by
circular symmetry. At the crossing time, determined by the two
normal components, the tangential location is independently
standard Gaussian on the hyperplane. Its probability of belonging
to the facet is $\sqrt{2\pi}\,\sigma_{ij}$. Lower-dimensional
faces are hit with probability zero. A change of label requires
a crossing, so
\[
 1-S(\cos\theta)\le\theta\sqrt{2/\pi}\sum_{i<j}\sigma_{ij}
           \le(1+o(1))\theta u/\sqrt\pi .
\]

Conversely, fix $y>0$ and let $q=\lfloor y/(\theta u)\rfloor$.
A union bound for changes of label along $q$ successive steps of
angle $\theta$ gives
$1-S(\cos(q\theta))\le q(1-S(\cos\theta))$. The successive
pairs have the same law by rotational invariance in $(X,Z)$.
Since $q\theta u\to y$, Lemma~\ref{lem:concur} gives
\[
 \liminf\frac{1-S(\cos\theta)}{\theta u}
       \ge\frac{1-F(y^2/2)}{y}.
\]
Letting $y\downarrow0$ proves the matching bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uniform}]
The fixed-angle claim follows from \eqref{eq:fixed}. If
$-u_0^2\log r\to0$, then $\theta u_0\to0$ and similarly for $u_1$.
For either code $\beta L=O((\theta u)^2)=o(\theta u)$.
Lemma~\ref{lem:smallangle} gives $L\Delta\sim\theta u/\sqrt\pi$,
so the ratio tends to $1/\sqrt a$. The positive finite limits
of $-u_0^2\log r$ were handled in \eqref{eq:transition}.
If it tends to infinity, pass to a subsequence with $r\le1/2$
or with $r\ge1/2$. In the latter range $\beta L_0\to\infty$.
Section~\ref{sec:outside} gives the limit $1/a$ in both cases. If
\eqref{eq:uniform} failed, we could choose a sequence with ratios
at least $1-o(1)$ and extract a subsequence on which
$-u_0^2\log r$ converges in $[0,\infty]$. Each possible limit
yields a contradiction.
\end{proof}

\section{Spherical caps at a prescribed collision probability}

We turn to Theorem~\ref{th:sharp}. Fix $0<r<1$ throughout the
remaining sections. Constants may depend on $r$. Write $n=k-1$
and take $n\ge4$. For a spherical cap of mass $p$ let $J(p)$ be
the probability that the directions of $X,Y$ both belong to it,
and put $j(p)=J(p)/p$.

For any cell of mass $p$ the probability that it contains both
directions is at most $J(p)$. To see this, integrate the joint
Gaussian density along two rays. Apart from a positive constant
the kernel at inner product $t$ is
\[
 \int_0^\infty\!\int_0^\infty
    (ab)^{k-1}\exp\left(-\frac{a^2+b^2-2rabt}{2(1-r^2)}\right)
    \,da\,db .
\]
It is increasing in $t$, so the spherical rearrangement inequality
of Baernstein and Taylor \cite{BT} applies to the two copies of
the cell. This is the cap comparison used in \cite{Laarhoven}.

\begin{lemma}[One and two directions]\label{lem:cap}
For $0<p\le1/2$ parametrize the cap by
$X_1\ge\sqrt v\,\|(X_2,\ldots,X_k)\|$, where $v\ge0$. Put
$w=nv/(1+v)$. Uniformly in $n$ and $v$,
\begin{align}
 p&\asymp \frac{(1+v)^{-n/2}}{\sqrt{1+w}},\label{eq:p}\\
 J(p)&\asymp
    \frac{[(1+v)(1+\beta v)]^{-n/2}}{1+w}.\label{eq:J}
\end{align}
\end{lemma}
\begin{proof}
Write $R,U$ for the lengths of the last $n$ coordinates of $X,Y$.
For one direction Mills' estimate gives
\[
 p=\E\Q(\sqrt v R)\asymp
       \E\frac{e^{-vR^2/2}}{1+\sqrt v R}.
\]
Absorbing the exponential into the Gaussian density gives the
factor $(1+v)^{-n/2}$ and replaces $R$ by
$\chi_n/\sqrt{1+v}$, where $\chi_n$ is the length of a standard
$n$-dimensional Gaussian. For $b\ge0$ and $d=1,2$,
\begin{equation}\label{eq:chi}
 \E(1+b\chi_n)^{-d}\asymp(1+b\sqrt n)^{-d}.
\end{equation}
The lower bound follows from $\Pr(\chi_n\le2\sqrt n)\ge3/4$.
For the upper bound use the trivial bound one and
$\E\chi_n^{-2}=1/(n-2)$ from the chi-square density, with
Cauchy--Schwarz for $d=1$. This proves \eqref{eq:p}.

Let $B_r(x,y)$ be the upper tail at $x,y\ge0$ of a standard
bivariate normal pair of correlation $r$. We use
\begin{equation}\label{eq:joint}
 \frac{c\,e^{-C(x-y)^2}}{(1+x)(1+y)}
 \le e^{(x^2+y^2)/(2(1+r))} B_r(x,y)
 \le \frac{C}{(1+x)(1+y)}.
\end{equation}
In fact the quadratic form in the negative log density at $a,b$ is
\[
  \frac{a^2+b^2}{2(1+r)}+\frac{r(a-b)^2}{2(1-r^2)} .
\]
Dropping the second term and integrating gives the upper bound.
For the lower bound integrate over the rectangle starting at $(x,y)$
with side lengths $1/(1+x)$ and $1/(1+y)$. The first term
increases by a bounded amount and the second is at most
$C(1+(x-y)^2)$ there.

Apply \eqref{eq:joint} at $x=\sqrt v R$, $y=\sqrt v U$. Multiplying
the density of the remaining coordinates by
$\exp(-v(R^2+U^2)/(2(1+r)))$ and normalizing gives the factor
$[(1+v)(1+\beta v)]^{-n/2}$. Indeed, in each coordinate pair the
sum and difference eigenvalues $1+r,1-r$ become
\[
   \frac{1+r}{1+v},\qquad \frac{1-r}{1+\beta v}
\]
under this change of measure. The common marginal variance
$\sigma^2$ is their average and satisfies
$\sigma^2\asymp(1+v)^{-1}$. In the new law both lengths have
marginal distribution $\sigma\chi_n$. By Cauchy--Schwarz and
\eqref{eq:chi} the expected reciprocal denominator in
\eqref{eq:joint} is $O((1+w)^{-1})$.

For a matching lower bound restrict both lengths to within
$4\sigma$ of $\sigma\sqrt n$. This event has probability at least
$3/4$ since $\E(\chi_n-\sqrt n)^2\le
\E(\chi_n^2-n)^2/n=2$. There $v(R-U)^2\le64v\sigma^2=O(1)$
and the denominator is $O(1+w)$. This proves \eqref{eq:J}.
\end{proof}

\begin{proposition}[Comparison at the effective number of cells]
\label{prop:transfer}
Every finite partition satisfies
\begin{equation}\label{eq:all}
 S_\PP(r)\le C_r j(P_\PP).
\end{equation}
Conversely, a code of $M$ independent uniform sites satisfies
\begin{equation}\label{eq:random}
 1/M\le P_\CC\le3/M,\qquad S_\CC(r)\ge c_r j(1/M)
\end{equation}
with probability $1-O(M^{-1/2})$ as $M\to\infty$, uniformly in $k\ge5$.
\end{proposition}
\begin{proof}
For $0<p\le q\le1$ we use the uniform comparisons
\begin{equation}\label{eq:mono}
 j(p)\lesssim j(q),\qquad j(q)/q\lesssim j(p)/p .
\end{equation}
For $p\le1/2$, Lemma~\ref{lem:cap} gives
\[
 j(p)\asymp \frac{(1+\beta v)^{-n/2}}{\sqrt{1+w}},
 \qquad
 \frac{j(p)}p\asymp
    \left(\frac{1+v}{1+\beta v}\right)^{n/2}.
\]
Since $v$ decreases with $p$, these formulas give both comparisons
below $1/2$. Above $1/2$ use $p^2\le J(p)\le p$ by
\eqref{eq:H} applied to a single indicator. Splitting at $1/2$
gives the mixed case. Thus, writing $P=P_\PP$, rearrangement gives
\[
  S_\PP(r)\le\sum_i p_i j(p_i)
    \lesssim j(P)\sum_i p_i\max(1,p_i/P)\le2j(P)
\]
after ignoring zero masses.

For the converse draw $M$ independent uniform sites on $S^{k-1}$.
For site $i$ let $A_i$ be the cap of mass $p=1/(4M)$ about it.
Write $\Pr_{X,Y}$ for probability at fixed sites, using cap
membership for directions. The sum of the probabilities that both
directions lie in $A_i$ is exactly $M J(p)$. Subtract
\[
 B=\sum_i\sum_{\ell\ne i}
  \Pr_{X,Y}\big(X,Y\in A_i,\ \{X\in A_\ell\}\cup\{Y\in A_\ell\}\big).
\]
On the retained events no rival can beat site $i$ on either
direction, so $S_\CC(r)\ge M J(p)-B$. Independence of site $\ell$
gives $\E B\le 2p(M-1)M J(p)\le M J(p)/2$.
Denote the summands by $B_{i\ell}$. Two of them with disjoint
index sets are independent. If the index sets share just one site,
the summands are conditionally independent given that site and
each conditional expectation is constant by rotational invariance.
Their covariance thus vanishes too. Each remaining product is
at most $J(p)$ times its first factor, so
\[
  \operatorname{Var} B\le 2J(p)\E B\le M J(p)^2 .
\]
Chebyshev's inequality gives $B\le3M J(p)/4$ except with
probability $O(1/M)$. On this event
$S_\CC(r)\ge M J(p)/4=j(p)/16\gtrsim j(1/M)$ by \eqref{eq:mono}.

To bound $P_\CC$, take two fresh independent uniform directions.
Conditionally on site $i$, the masses of the two caps of competitors
beating it are independent uniforms on $[0,1]$ by the probability
integral transform. Given the directions and site $i$, the union
has mass at least the larger of these two numbers. Therefore
\[
 \E P_\CC\le M\int_0^1 2t(1-t)^{M-1}\,dt=\frac{2}{M+1}.
\]
The same argument for four independent directions gives
\[
 \E p_i^4\le \int_0^1 4t^3(1-t)^{M-1}\,dt=O(M^{-4}),
 \qquad \E p_{\max}^4\le\sum_i\E p_i^4=O(M^{-3}),
\]
where $p_i$ are the random Voronoi masses and $p_{\max}=\max_i p_i$.
Resample site $i$ independently and use primes for the new
partition. Only directions in the old or the new cell $i$ can
change label. Hence
\[
 |P_\CC-P_{\CC'}|\le
 (p_{\max}+p'_{\max})\sum_j|p_j-p'_j|
 \le 2(p_{\max}+p'_{\max})(p_i+p'_i).
\]
Cauchy--Schwarz bounds the expected square by $O(M^{-7/2})$.
Summing these bounds over $i$ gives
$\operatorname{Var}P_\CC=O(M^{-5/2})$. Indeed, expose the sites
in order. The $i$th difference in the conditional expectation
martingale is the conditional expectation of $P_\CC-P_{\CC'}$
given the first $i$ sites. Apply Jensen's inequality and sum the
orthogonal squared differences. Thus $P_\CC\le3/M$ except with
probability $O(M^{-1/2})$, and $P_\CC\ge1/M$ by Cauchy--Schwarz.
Combining the two probability bounds proves \eqref{eq:random}.
\end{proof}

\section{Optimizing the number of cells}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
For $T\ge\log 2$ let $v,w$ be the cap parameters in
Lemma~\ref{lem:cap} at mass $e^{-T}$ and define
\[
 h(v)=\log(1+\beta v)-\beta\log(1+v),\qquad
 A_n(T)=\frac n2 h(v)+\frac{1-\beta}{2}\log(1+w).
\]
The cap estimates give, uniformly in $T$,
\begin{align}
 T&=\tfrac n2\log(1+v)+\tfrac12\log(1+w)+O(1),
                   \label{eq:T}\\
 -\log j(e^{-T})&=\beta T+A_n(T)+O_r(1). \label{eq:A}
\end{align}
By Proposition~\ref{prop:transfer} every partition with
$T=\log(1/P_\PP)\ge\log 2$ satisfies
\begin{equation}\label{eq:trade}
 \Delta_\PP(r)\ge\frac{A_n(T)-O_r(1)}{T}.
\end{equation}
For $T=\log M\to\infty$, random codes of size $M$ satisfy
$\Delta_\CC(r)\le(A_n(T)+O_r(1))/T$ with probability tending
to one. Indeed, on the event in \eqref{eq:random} their log inverse
far probability is at least $T-\log 3$, and replacing this by
$T$ costs $O_r(1/T)$ in the ratio since $j(e^{-T})\ge e^{-T}$.

\paragraph{The candidate range.}
Set $T_0=\tfrac12\sqrt{n\log n/\beta}$. Uniformly for $T\asymp T_0$,
\eqref{eq:T} implies $v=2T/n+O_r(\log n/n)$, since
$w\le n$ and $v=O_r(T/n)$. Hence $nv^3=o(1)$,
$nv^2=4T^2/n+o(1)$ and $w\sim2T$. Taylor expansion gives
\[
 h(v)=\tfrac12\beta(1-\beta)v^2+O_r(v^3).
\]
Consequently in this range
\begin{equation}\label{eq:balance}
 \frac{A_n(T)}{(1-\beta)T}
    =\frac{\beta T}{n}
       +\frac{\log n+\log\log n+O_r(1)}{4T}.
\end{equation}
Here and below constants for a comparable range may also depend
on its two fixed comparison factors. For
$M=\lceil e^{T_*}\rceil$, we have $\log M=T_0+o(1)$, since
$k=n+1$. Substitution gives the upper bound in \eqref{eq:dim}.
In detail, if $l=\log n$, the sum of the two terms at $T_0$ is
\[
  \sqrt{\frac{\beta l}{n}}
  \left(1+\frac{\log l+O_r(1)}{2l}\right)
   =\sqrt{\frac{\beta}{n}\big(l+\log l+O_r(1)\big)} .
\]

\paragraph{Localization.}
It remains to show that any sequence competitive with this bound
falls in the range of \eqref{eq:balance}. Suppose
$\Delta_\PP(r)=O_r(\sqrt{\log n/n})$. First $P=P_\PP\to0$.
Otherwise take a subsequence with a positive limit for $P$,
and let $p_{\max}\ge P$ be the largest mass. If the limit is
less than one, $p_{\max}\le\sqrt P$ stays bounded away from one
as well. In \eqref{eq:jensen} there is then a fixed positive
loss from this cell alone, by \eqref{eq:borell}, continuity and
the strict inequality in \eqref{eq:hc} for a half-space.
This contradicts $\Delta_\PP\to0$. If $P\to1$, put
$p_{\max}=1-\eps$. The event that both directions receive the
same label requires both to be in this cell or both outside.
By \eqref{eq:hc} applied to its complement,
\[
 S_\PP(r)\le1-2\eps+2\eps^{1+\beta},\qquad
 P=1-2\eps+O(\eps^2).
\]
Since $S_\PP(r)\ge P$, we obtain $\rho_\PP\to1$, also impossible.

Thus $T\to\infty$. We must have $v\to0$, because $h(v)>0$
for $v>0$ by strict concavity of the logarithm and
$h(v)/\log(1+v)\to1-\beta$ at infinity. On $v\ge v_0>0$,
\eqref{eq:T} and \eqref{eq:trade} would bound $\Delta_\PP$
away from zero. It follows that $nv\to\infty$, $w\sim nv\sim2T$,
and
\[
 \frac{\Delta_\PP}{1-\beta}
 \ \ge\ (1-o(1))\left(\frac{\beta T}{n}
                              +\frac{\log T}{2T}\right).
\]
The first term forces $T=O_r(T_0)$. The second forces
$T=\Omega_r(T_0)$, since $(\log T)/T$ decreases for $T>e$
and evaluating it at any sufficiently small fixed multiple
of $T_0$ would exceed the allowed bound. This proves localization.

\paragraph{The lower bound and rigidity of the scale.}
For a lower bound on the infimum we may restrict attention to
partitions with excess at most twice the leading upper bound.
The localization argument places them in a common comparable
range, by taking a contradicting sequence otherwise. Now
\eqref{eq:trade}, \eqref{eq:balance} and the arithmetic-geometric
mean inequality give
\[
 \frac{\Delta_\PP}{1-\beta}
 \ge \frac{\beta T}{n}+
          \frac{\log n+\log\log n-C_r}{4T}
 \ge \sqrt{\frac{\beta}{n}(\log n+\log\log n-C_r)}.
\]
Replacing $n$ by $k$ changes only the bounded remainder inside
the parentheses. Finally, along a sequence attaining the leading
term, any subsequential limit $x$ of $T/T_0$ is positive and
finite. Dividing the first bound by $\sqrt{\beta\log n/n}$
gives $1\ge(x+x^{-1})/2$, whence $x=1$.
This proves \eqref{eq:size} and completes the proof.
\end{proof}

\section{Scope and further questions}

The uniform comparison uses a code chosen independently of the
angle. The optimized size in Theorem~\ref{th:sharp} depends on
the angle. The scale rigidity in \eqref{eq:size} rules out
simultaneously attaining the optimal leading excess at two
distinct fixed angles with a single sequence of partitions.

The bounded term in \eqref{eq:dim} is left open. Determining it
would require tighter control of the loss in passing from one
ideal cap to an entire partition. A separate algorithmic question
is whether linear decoding with linear storage can remove a fixed fraction
of the orthoplex excess. Theorem~\ref{th:linear} gives a vanishing
fraction. The cyclic construction removes a fixed fraction at
a higher decoding cost.

\begingroup
\small
\raggedright

\endgroup

\medskip
\noindent\small\textit{Provenance.} AI-generated research manuscript.
The proofs have received an internal review. Independent review
and formal verification are pending.
\end{document}